\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,fancyhdr,booktabs,graphicx,hyperref}
\definecolor{ink}{RGB}{23,48,75}
\definecolor{accent}{RGB}{0,99,87}
\definecolor{fire}{RGB}{177,65,17}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},pdfsubject={Graph theory project initiated by boring},
 pdftitle={An exponential gap between power domination and graph burning}}
\fancypagestyle{opening}{\fancyhead{}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\lead}[1]{\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\initiator}{\raisebox{-2bp}{\includegraphics[height=12bp]{name.pdf}}}
\newcommand{\gp}{\gamma_P}
\newcommand{\G}{G_{d,h}}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\DeclareMathSizes{10}{10}{8}{7}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{accent}\textsc{Graph theory \enspace / \enspace Propagation processes}}\par
\vspace{6pt}
\noindent{\color{ink}\LARGE\bfseries An exponential gap between power\\[3pt] domination and graph burning\par}
\vspace{6pt}
\noindent{\color{ink}Project initiator \initiator\ (boring)\quad\textbar\quad AI-generated with \textbf{OpenAI Codex}}\par
\vspace{2pt}
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\begin{quote}\small
\textbf{Abstract.}
We construct a connected graph on 30 vertices with burning number
five and power domination number six. It is simultaneously outerplanar,
chordal, claw-free, $K_4$-free and subcubic. This refutes four
machine-generated inequalities in the AutoGraphForge catalogue.
More generally, among connected claw-free subcubic graphs of burning
number $k$, the largest power domination number has order $2^{k/2}$.
We give exact parameters for the examples realizing this growth.
Without the degree bound, even burning number four allows unbounded
power domination on chordal claw-free graphs.
\end{quote}
\sect{Two propagation rules}
All graphs are finite, simple and undirected. Write $B_r(v)$ for the
vertices at distance at most $r$ from $v$. The \emph{burning number}
$b(G)$ is the least $k$ for which some $x_1,\ldots,x_k$ satisfy
\[
 V(G)=\bigcup_{i=1}^k B_{k-i}(x_i).
\]
This is the usual round process \cite{B}. A fire started in round $i$
travels one edge per subsequent round. A proposed ignition already on
fire can be replaced by any unburnt vertex, since the earlier fire
covers its future spread. If all vertices have burnt we are done.

For \emph{power domination} \cite{P}, monitors at $S$ initially observe
the closed neighbourhood $N[S]$. An observed vertex with just one
unobserved neighbour can then observe that neighbour. The minimum
number of monitors needed to observe the whole graph is $\gp(G)$.

\lead{The question.}
The AutoGraphForge list \cite{A,L} proposes $\gp(G)\le b(G)$ for
claw-free graphs with any one of four further conditions: planar,
chordal, $K_4$-free, or subcubic. Here claw-free means having no induced
$K_{1,3}$, and subcubic means having maximum degree at most three.
The same example below refutes all four proposals. These are generated
candidates. The question here concerns the comparison of two graph
parameters and is separate from the classical burning number problem
in terms of graph order.

\lead{Mechanism.}
A fire can travel along both edges leading into a pair of unseen
vertices. A power domination force must wait until just one of them
is unseen. Repeating this local obstruction at the leaves of a
branching network makes the monitoring cost grow exponentially
in the time needed to burn the network.

\newpage
\sect{A counterexample that can be checked by hand}
Start with ten disjoint triangles. In the drawing, the three edges
from the top triangle and the six edges to the bottom row are bridges.
Each vertex has at most one neighbour outside its own triangle.
\begin{center}
\includegraphics[width=424bp]{network.pdf}
\par\smallskip
{\small\color{accent}\textbf{Teal squares} mark the six monitors.\qquad
\color{fire}\textbf{Orange rings} mark four fire sources.}
\end{center}
\lead{Six monitors are necessary.}
Each bottom triangle has two vertices with no neighbours outside that
triangle. If the triangle has no monitor, both vertices start unobserved.
The only possible first force into this pair would come from their
common neighbour, which still sees two unobserved neighbours.
This is impossible. The six bottom triangles are disjoint.

\lead{Six suffice.}
Place monitors at $12,15,18,21,24,27$. They observe all six bottom
triangles and both lower corners of each middle triangle. Those corners
can force the upper corners $3,6,9$, which in turn force $0,1,2$.

\lead{Five rounds suffice.}
The balls $B_4(0)$, $B_3(6)$, $B_2(10)$ and $B_1(27)$ cover the
graph. For a five-round schedule one can use vertex $13$ as the final
ignition. A monitor and a fire source may occupy the same vertex in
these separate experiments.

\lead{Four rounds cannot suffice.}
Mark one lower corner of each bottom triangle, say
$13,16,19,22,25,28$. Two marks below the same middle triangle are
at distance five. Marks in different branches are at distance nine.
Balls of radii $3,2,1,0$ can therefore cover at most $2,1,1,1$
marks respectively. This leaves at least one of the six uncovered.

\newpage
\sect{An infinite family with exact parameters}
Let $d\in\{2,3\}$ and $h\ge2$. Take a rooted tree of height $h$ whose
root has $d$ children, whose other internal vertices have two children
each, and whose leaves are all at depth $h$. Replace each tree vertex
by a triangle. For each tree edge join the corresponding triangles by
one edge, using distinct ports for the incident edges at each triangle.
Call the resulting graph $\G$. An \emph{entrance} is the port toward
the parent. An \emph{exit} is a port toward a child.

Every edge joining two triangles is a bridge. Thus every cycle is a
triangle, giving chordality and exclusion of $K_4$. The graph is
outerplanar by attaching each child triangle along a bridge in the
outer face. It is subcubic, and a vertex of degree three has two
adjacent neighbours, excluding an induced claw.

\begin{thm}\label{exact}
For the graph $\G$ one has
\[
 |V(\G)|=3\big(1+d(2^h-1)\big),\qquad
 \gp(\G)=d\,2^{h-1},\qquad b(\G)=2h+d-2.
\]
\end{thm}
\begin{proof}
Counting triangles gives the order. The obstruction in Section~2
requires a monitor in every leaf triangle. Conversely, monitor all
leaf entrances. Once both child subtrees are observed and both exits
of a nonroot triangle have been observed from below, either exit can
force its entrance. The entrance then observes the corresponding
exit of its parent. Induction reaches the root. For $d=2$ its last
unused port is forced by either of the observed ports.

Mark one nonentrance vertex per leaf. If two marked leaves have
lowest common ancestor $j$ levels above them, their distance is $4j+1$.
Indeed each mark is $2j$ edges from the relevant exit of that ancestor,
and its two exits are adjacent. The bridges make the route compulsory.

A radius-zero ball covers at most one mark. For $1\le r\le 2h$ a ball
of radius $r$ covers at most $2^{\lfloor(r-1)/2\rfloor}$ marks.
To see this, put $t=\lfloor(r-1)/2\rfloor<h$. All marks in the ball
must share their ancestor at depth $h-t$, since otherwise two have
distance at least $4(t+1)+1>2r$. That ancestor is below the root and
has $2^t$ descendant leaves. In $2h-1$ rounds the total capacity is
\[
 1+2\sum_{t=0}^{h-2}2^t=2^h-1.
\]
In $2h$ rounds it is $3\cdot2^{h-1}-1$ after adding the next ball.
The first bound is one short for $d=2$ and the second one short
for $d=3$.

\noindent\emph{A matching cover.}
For $d=3$ first use a ball of radius $2h$ at the root exit of the
first branch, covering that branch. In both cases two branches remain.
Use a ball of radius $2h-1$ at the entrance of one of them. It covers
that branch and the entire root triangle.

Let $X$ be the top triangle in the final branch. Place a ball of
radius $2h-2$ at its left exit. This covers $X$ and the subtree below
that exit. A ball of radius $2h-3$ at the entrance of the right child
covers the remaining subtree. These radii are consecutive and available
even when $h=2$. Unused smaller balls can be placed arbitrarily.
This proves the upper bound.
\end{proof}

\newpage
\sect{The largest possible growth rate}
For $k\ge4$ let $M(k)$ be the largest $\gp(G)$ over connected,
claw-free subcubic graphs with $b(G)=k$. We give a local counting
argument related to degree--diameter bounds for claw-free graphs
\cite{D}. Counting around each source separately keeps the dependence
on its remaining number of rounds.

\begin{thm}\label{growth}
For every $k\ge4$,
\[
 2^{k/2}\le M(k)\le
 \frac{8}{\sqrt 2-1}\big(2^{k/2}-1\big).
\]
The lower bound holds even with all the additional restrictions of
Section~3.
\end{thm}
\begin{proof}
Use $d=2$ for $k=2h$ and $d=3$ for $k=2h+1$. In the latter case
$3\cdot2^{h-1}\ge2^{h+1/2}$. This proves the lower bound.

Fix a breadth-first tree from any vertex and write $L_i$ for its
$i$th layer. A nonroot vertex has at most two children. If it has
two, neither can be adjacent to its parent, since their layer
indices differ by two. Claw-freeness forces the children to be
adjacent to each other. Each then has at most one child of its own.
A vertex with only one child also has at most two grandchildren.
Thus $|L_{i+2}|\le2|L_i|$ for $i\ge1$.

We have $|L_1|\le3$ and $|L_2|\le4$. For three neighbours at the
root at least one pair is adjacent, using two of the six available
incidences. With at most two neighbours the same bound is immediate.
Summation gives $|B_{2t}|\le7\cdot2^t-6$ and
$|B_{2t+1}|\le10\cdot2^t-6$. Hence $|B_r|\le8\cdot2^{r/2}$.
A burning cover gives $\gp(G)\le |V(G)|\le
8\sum_{r=0}^{k-1}2^{r/2}$, as required.
\end{proof}

\lead{Both parities occur.}
The following values come directly from Theorem~\ref{exact}.
For a fixed $d$, increasing the height by one doubles the number
of required monitors while adding just two burning rounds.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}crrrr@{}}
\toprule
Root branches $d$ & Height $h$ & Vertices & $b$ & $\gp$\\
\midrule
2 & 2 & 21 & 4 & 4\\
3 & 2 & 30 & 5 & 6\\
2 & 3 & 45 & 6 & 8\\
3 & 3 & 66 & 7 & 12\\
2 & 4 & 93 & 8 & 16\\
3 & 4 & 138 & 9 & 24\\
\bottomrule
\end{tabular}
\end{center}

\newpage
\sect{Consequences and verification}
\lead{Other catalogue inequalities.}
The same family violates both proposed linear estimates
$\gp\le 2b-2$ and $\gp\le 3b-5$ from \cite{L}. For example
$G_{3,4}$ has $138$ vertices, burning number $9$ and power
domination number $24$. The two proposed upper bounds give $16$
and $22$. By Theorem~\ref{exact} no affine upper bound in $b$
holds throughout this restricted class.

\begin{prop}
Among connected chordal claw-free graphs with burning number four,
the power domination number is unbounded.
\end{prop}
\begin{proof}
For $q\ge4$ start with a clique on $q$ vertices and attach a private
triangle to each vertex by a bridge. The graph is chordal. At any
clique vertex all but one of the neighbours form a clique, and at
any triangle vertex two neighbours are adjacent. Thus it is claw-free.
The leaf argument gives $\gp=q$, attained by monitoring all entrances.
Each clique vertex has eccentricity three, so four rounds suffice.
Pick one nonentrance vertex in each triangle. These $q$ marks are
pairwise at distance five. Three balls of radii $2,1,0$ can cover
at most three marks.
\end{proof}

\lead{Finite check.}
The script \texttt{anc/verify.py} uses only the Python standard
library. For $G_{3,2}$ it checks all $\binom{30}{5}=142\,506$
sets of five monitors and all $30^4=810\,000$ ordered four-centre
lists, allowing repetitions. The best such list covers $25$ vertices.
It also checks the constructive bounds through height seven.
The script \texttt{anc/check\_drawing.py} reads the graph directly from page~2. Neither calculation is needed for the proofs.

\lead{Disclosure.}
\initiator\ (boring) initiated the project. OpenAI Codex selected the
question, derived the proofs, wrote the manuscript and implemented the
checks. No independent human review, priority claim or formal proof
is asserted.

\end{document}